\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[margin=1.2in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\VC}{VCdim}
\newcommand{\Leg}{\mathrm{Leg}}
\newcommand{\eps}{\varepsilon}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\title[VC-dimension of quadratic residues]{The VC-dimension of quadratic residues:\texorpdfstring{\\}{ }beyond the constant \texorpdfstring{$1/2$}{1/2}}
\author{Xiaoyu Li}
\address{University of New South Wales}
\email{xiaoyulics@gmail.com}
\date{30 November 2026}

\begin{document}

\begin{abstract}
We prove that the translates of the nonzero squares in $\F_q$ have VC-dimension at least
$\log_3 q - O(\log\log q) = (\log_3 2 - o(1))\log_2 q$, where $\log_3 2 = 0.6309\ldots$, breaking the
classical $1/2$-barrier established by McDonald, Sahay and Wyman. More strongly, every subset of $\F_q$ of
size roughly $0.84\log_2 q$ contains a shattered subset of three-quarters of its size. The proof is short and
conceptual: a second-moment estimate via the Weil bound controls the number of \emph{omitted} sign patterns,
and the Sauer--Shelah lemma converts the resulting abundance of realised patterns into a large shattered
coordinate set.

Replacing the Weil bound by the generalised Riemann hypothesis for real Dirichlet $L$-functions yields the
analogous bound $\log_3 N - O(\log\log N)$ for the family of Legendre symbols $n \mapsto \leg{n}{p}$ indexed
by odd primes $p \le N$, together with an explicit version valid for all $N \ge 2^{45}$.
\end{abstract}

\maketitle

\section{Introduction}

Let $q$ be an odd prime power and let $S_q \subseteq \F_q$ be the set of nonzero squares. A subset
$Y \subseteq \F_q$ is \emph{shattered} by the translates of $S_q$ if every subset $A \subseteq Y$ arises as
$A = Y \cap (S_q + x)$ for some $x \in \F_q$. The VC-dimension $\VC(S_q)$ is the maximum cardinality of a
shattered subset of $\F_q$---equivalently, the VC-dimension of the neighbourhood system of the Paley (di)graph
on $\F_q$. Counting translates gives the immediate upper bound $\VC(S_q) \le \log_2 q$.

In the other direction, McDonald, Sahay and Wyman~\cite{MSW} showed that for every $\delta > 0$ and all
sufficiently large $q$, \emph{every} subset of $\F_q$ of size at most $(1/2 - \delta)\log_2 q$ is shattered.
In particular,
\begin{equation}\label{eq:msw}
\VC(S_q) \ge \Bigl(\tfrac12 - o(1)\Bigr)\log_2 q.
\end{equation}
For $q \equiv 1 \pmod 4$, this universal shattering property is the classical existentially closed property
of Paley graphs, established by the same character-sum argument~\cite{BEH,BT}. McDonald, Sahay and Wyman
conjectured that $\VC(S_q) = (1 + o(1))\log_2 q$, remarking that ``breaking the $1/2$-barrier here would
require new insights''~\cite{MSW}. The constant $1/2$ has remained the best lower bound in subsequent
work~\cite{RS,BBC}.

Our main result breaks this barrier and raises the constant from $1/2$ to $\log_3 2 \approx 0.6309$.

\begin{theorem}\label{thm:main}
For every odd prime power $q \ge 2^{40}$,
\[
\VC(S_q) \ge \log_3 q - 3\log_3\log_2 q - 4.
\]
More precisely, let $k = \lfloor(\log_2 q - 3\log_2\log_2 q - 5)/c_0\rfloor$ with
$c_0 = \tfrac34\log_2 3$. Then \emph{every} $k$-element subset of $\F_q$ contains a shattered subset of size
$\lceil 3k/4\rceil$, which is at least the right-hand side above. In particular,
$\VC(S_q) \ge (\log_3 2 - o(1))\log_2 q$.
\end{theorem}

Here $k \approx 0.84\log_2 q$. Theorem~\ref{thm:main} is a quantitative consequence of a sharp finite-field
criterion (Theorem~\ref{thm:finite}) that works on any prescribed $k$-element subset $Y \subseteq \F_q$.
Both Theorem~\ref{thm:finite} and Theorem~\ref{thm:grh} below stem from a single combinatorial principle
(Proposition~\ref{prop:abstract}): if every nontrivial Fourier coefficient of a measure on $\{\pm 1\}^k$ is
small, then its high-mass support shatters a large set of coordinates.

The same method governs the dual setting in which the modulus varies. For $N \ge 3$, consider the family of
functions on the positive integers
\[
\Leg_N = \Bigl\{\, n \mapsto \leg{n}{p} : p \text{ an odd prime},\ p \le N \Bigr\}.
\]
A finite set of positive integers is shattered by $\Leg_N$ if every assignment of signs $\pm 1$ on it occurs
as the restriction of some member of $\Leg_N$. Trivially $\VC(\Leg_N) \le \log_2 \pi(N)$. Under the
generalised Riemann hypothesis (GRH), the $1/2$-barrier $\VC(\Leg_N) \ge (\tfrac12 - o(1))\log_2 N$ follows
from conditional bounds of Lamzouri, Li and Soundararajan~\cite[Theorem~1.4]{LLS} on the least prime in a
coset of a subgroup of index $2^k$ in $(\mathbb{Z}/r\mathbb{Z})^*$ (with $r = 8\,l_2\cdots l_k$; for the
constant pattern see also~\cite{Sch,PS}). Our method lifts this constant to $\log_3 2$ as well.

\begin{theorem}\label{thm:grh}
Assume the generalised Riemann hypothesis for the $L$-functions of all primitive real Dirichlet characters.
Then, as $N \to \infty$,
\[
\VC(\Leg_N) \ge \log_3 N - O(\log\log N),
\]
and a shattered set of this size lies among the first $\lfloor \log_2 N\rfloor$ primes.
\end{theorem}

In Section~4 we also establish an explicit version (Theorem~\ref{thm:explicit}): assuming the Riemann
hypothesis for the Dedekind zeta functions of all real quadratic fields,
$\VC(\Leg_N) \ge \log_3 N - 6\log_3\log_2 N - 1$ for every $N \ge 2^{45}$.

A distinctive feature of Theorem~\ref{thm:grh} relative to Theorem~\ref{thm:main} is the scale of the
conductors: the character sums over primes $p \le N$ involve real characters of conductor up to
$N^{\Theta(\log\log N)}$, vastly exceeding the length of the sum. Accordingly, the GRH estimate for
$\sum_{p \le x}\xi(p)$ is required uniformly in the conductor (Lemma~\ref{lem:grh}). The resulting
logarithmic losses enter only into the secondary term $O(\log\log N)$.

\begin{remark}[Status of GRH]\label{rem:status}
Theorem~\ref{thm:grh} uses GRH only for the quadratic Dirichlet characters $\leg{D}{\cdot}$ attached to
positive fundamental discriminants $D$. Recently, proofs of GRH for all Dirichlet $L$-functions
(formalised in Lean~4)~\cite{Alp1,Alp2} and for the Dedekind zeta functions of totally real and CM
fields~\cite{AxM} have been announced. Since $\zeta_{\Q(\sqrt{d})}(s) = \zeta(s) L(s, \leg{D}{\cdot})$ for
squarefree $d > 1$, either result encompasses the hypotheses of Theorems~\ref{thm:grh}
and~\ref{thm:explicit}. Pending independent refereeing and verification of these announcements, we state
both theorems conditionally; once confirmed, they hold unconditionally and yield an affirmative answer to
Question~\ref{q:uncond}.
\end{remark}

\subsection*{The mechanism}
Fix $k$ points in $\F_q$ and consider the $2^k$ sign patterns $\eps \in \{\pm 1\}^k$ of the quadratic
character on them. Expanding the count $N(\eps)$ of translates realising $\eps$ in characters yields
$N(\eps) = q/2^k + \text{(error)}$, where the Weil bound controls each error term pointwise by roughly
$k\sqrt{q}$. To guarantee that \emph{every} pattern is realised requires $q/2^k > k\sqrt{q}$, forcing
$k < \tfrac12\log_2 q$; this pointwise threshold is the origin of the constant $1/2$ in~\cite{BEH,BT,MSW}.

Yet the error terms are much smaller on average. By Parseval's identity---the $L^2$ form of the small-bias
principle~\cite{AGHP}---the sum of squared deviations across all $2^k$ patterns is at most $k^2 q$, so at most
roughly $k^2 4^k / q$ patterns can be omitted. Throughout the range $\tfrac12\log_2 q < k < \log_2 q$, this
omitted set is a vanishing fraction of $\{\pm 1\}^k$. While an almost-full family on $k$ coordinates need
not shatter all $k$ coordinates, the Sauer--Shelah lemma guarantees that it shatters some $d$-element
subset as soon as the number of omitted patterns falls below $\sum_{i=d}^k \binom{k}{i}$. Pushing $k$
upward buys room at the cost of more omitted patterns; optimising $d/k$ selects the proportion $d = 3k/4$
and delivers $d \approx \log_3 q$.

\subsection*{Context and related notions}
The threshold $\tfrac12\log_2 q$ governs \emph{universal} shattering: the largest $m$ such that \emph{every}
$m$-element set is shattered. This invariant is the \emph{family complexity} of Ahlswede, Khachatrian,
Mauduit and S\'ark\"ozy~\cite{AKMS}, and coincides with the $m$-existentially-closed property for Paley
graphs~\cite{BEH,BT}. For families generated by Legendre symbols of polynomial values modulo a fixed prime,
the known lower bounds on family complexity likewise stand at half the trivial upper bound~\cite{Gy}, and
indeed $1/2$ may be sharp for universal shattering of $S_q$~\cite[Section~5.1]{MSW}.

VC-dimension relaxes universality to existence, asking merely for \emph{some} shattered set of large size.
Mauduit and S\'ark\"ozy~\cite{MS} highlighted the potential gap between family complexity and VC-dimension
for abstract and random set systems; for genuinely random subsets of a finite group, Rodgers and
Sahay~\cite{RS} have determined the VC-dimension asymptotically. Theorem~\ref{thm:main} shows that for the
translates of $S_q$, VC-dimension strictly exceeds the known lower bound for family complexity by the factor
$2\log_3 2 \approx 1.262$---and indeed every subset of size $0.84\log_2 q$ already harbours a shattered
subset of three-quarters of its size. Crucially, the argument exploits square-root cancellation in character
sums with polynomial arguments via the Weil bound, achieving far stronger shattering than is available for
general pseudorandom graphs~\cite{PSTN}.

\subsection*{Notation}
We write $\log_b$ for the base-$b$ logarithm and $\ln$ for the natural logarithm. The binary entropy
function is $H(x) = -x\log_2 x - (1-x)\log_2(1-x)$, and we set
\[
c_0 := 2 - H(3/4) = \tfrac34\log_2 3 = 1.18872\ldots\,.
\]
For $\eps \in \{\pm 1\}^k$ and $T \subseteq [k] = \{1,\dots,k\}$, we put $\eps_T = \prod_{i \in T}\eps_i$.
A family $F \subseteq \{\pm 1\}^k$ \emph{shatters} $I \subseteq [k]$ if the projection of $F$ onto the
coordinates in $I$ is all of $\{\pm 1\}^I$.

\section{From small bias to shattering}

This section isolates the abstract combinatorial mechanism underlying all of our theorems.

\begin{lemma}[Small bias leaves few patterns omitted]\label{lem:count}
Let $k \ge 1$ and $\nu \colon \{\pm 1\}^k \to \mathbb{R}$. For $T \subseteq [k]$, set
$S_T = \sum_{\eps \in \{\pm 1\}^k} \eps_T\,\nu(\eps)$. Suppose that $S_\emptyset = m > 0$ and
$|S_T| \le B$ for all nonempty $T \subseteq [k]$. Then
\[
\#\bigl\{\eps \in \{\pm 1\}^k : \nu(\eps) \le m/2^{k+1}\bigr\} \le \frac{4^{k+1} B^2}{m^2}.
\]
\end{lemma}

\begin{proof}
Fourier inversion gives $\nu(\eps) = 2^{-k}\sum_{T \subseteq [k]} \eps_T S_T$. By orthogonality of the
characters $\eps \mapsto \eps_T$,
\[
\sum_{\eps \in \{\pm 1\}^k} \Bigl(\nu(\eps) - \frac{m}{2^k}\Bigr)^2
= 2^{-k}\sum_{T \neq \emptyset} S_T^2 \le B^2.
\]
Every $\eps$ with $\nu(\eps) \le m/2^{k+1}$ contributes at least $(m/2^{k+1})^2$ to the left-hand side, and
the bound follows.
\end{proof}

\begin{lemma}[Almost-full families shatter large coordinate sets]\label{lem:shatter}
Let $F \subseteq \{\pm 1\}^k$ and let $M = 2^k - |F|$ be the number of omitted patterns.
\begin{enumerate}
\item If $0 \le d \le k$ and $M < \sum_{i=d}^k \binom{k}{i}$, then $F$ shatters some $I \subseteq [k]$ with
$|I| = d$.
\item If $k \ge 8$ and $M < 2^{H(3/4)k - 2.81}/(k+1)$, then $F$ shatters some $I \subseteq [k]$ with
$|I| = \lceil 3k/4\rceil$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By the Sauer--Shelah lemma~\cite{Sa,Sh,VC}, any family shattering no $d$-element coordinate set has
cardinality at most $\sum_{i=0}^{d-1} \binom{k}{i}$. Since $|F| = 2^k - M > \sum_{i=0}^{d-1} \binom{k}{i}$,
some $d$-element set must be shattered.

(2) Let $d = \lceil 3k/4\rceil$ and $x = d/k$, so that $3/4 \le x < 3/4 + 1/k \le 7/8$. The $k+1$
probabilities $\binom{k}{j} x^j (1-x)^{k-j}$ sum to $1$ and attain their maximum at $j = d$, whence
$\binom{k}{d} \ge 2^{kH(x)}/(k+1)$. Because $H$ is concave and its derivative $H'(t) = \log_2((1-t)/t)$
satisfies $H'(t) \ge \log_2(1/7) > -2.81$ on $[3/4, 7/8]$, we obtain
\[
H(x) \ge H(3/4) + (x - 3/4)H'(x) \ge H(3/4) - \frac{2.81}{k}.
\]
Consequently $\sum_{i=d}^k \binom{k}{i} \ge \binom{k}{d} \ge 2^{H(3/4)k - 2.81}/(k+1) > M$, and part~(1)
applies.
\end{proof}

Combining the two lemmas yields the unifying criterion used throughout the paper.

\begin{proposition}\label{prop:abstract}
Let $k \ge 1$, let $\nu \colon \{\pm 1\}^k \to \mathbb{R}$, and let $S_T$, $m > 0$ and $B$ be as in
Lemma~\ref{lem:count}. Set $F = \{\eps \in \{\pm 1\}^k : \nu(\eps) > m/2^{k+1}\}$.
\begin{enumerate}
\item If $0 \le d \le k$ satisfies
\[
\sum_{i=d}^k \binom{k}{i} > \frac{4^{k+1} B^2}{m^2},
\]
then $F$ shatters some $I \subseteq [k]$ with $|I| = d$.
\item If $k \ge 8$ and
\[
\frac{2^{H(3/4)k - 2.81}}{k+1} > \frac{4^{k+1} B^2}{m^2},
\]
then $F$ shatters some $I \subseteq [k]$ with $|I| = \lceil 3k/4\rceil$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:count}, $F$ omits at most $4^{k+1} B^2 / m^2$ patterns, so Lemma~\ref{lem:shatter}(1)
and~(2) apply directly.
\end{proof}

When $\nu/m$ is a probability distribution, $B/m$ is an upper bound on its bias in the sense of~\cite{AGHP}.

\begin{remark}[Sharpness and the origin of $\log_3 2$]\label{rem:opt}
Lemma~\ref{lem:shatter}(1) is best possible: the Hamming ball of vectors with fewer than $d$ entries equal
to $-1$ omits exactly $\sum_{i=d}^k \binom{k}{i}$ patterns and shatters no set of size $d$. Thus the
cardinality of the omitted set alone cannot force a larger shattered set.

When $M \approx 4^k / q$ and $d = xk$ with $x \in [1/2, 1]$, the condition $M < \sum_{i=d}^k \binom{k}{i}$
asymptotically becomes $k(2 - H(x)) < \log_2 q$, giving
\[
d \approx \frac{x}{2 - H(x)}\,\log_2 q.
\]
The function $x \mapsto x/(2 - H(x))$ equals $1/2$ at both endpoints $x = 1/2$ and $x = 1$, and its
derivative has the sign of $2 + \log_2(1-x)$. Hence it has a unique critical point on $[1/2, 1]$, located at
$x = 3/4$, where it attains its maximum $1/\log_2 3 = \log_3 2$.
\end{remark}

\section{Quadratic residues in finite fields}

Let $q$ be an odd prime power and let $\chi$ be the quadratic character of $\F_q$, with $\chi(0) = 0$. Call
a $k$-element subset $Y = \{y_1,\dots,y_k\} \subseteq \F_q$ \emph{strongly shattered} if for every
$\eps \in \{\pm 1\}^k$ there exists $x \in \F_q \setminus Y$ such that $\chi(y_i - x) = \eps_i$ for all
$i \in [k]$. For such $x$ none of the differences $y_i - x$ vanishes, so
$Y \cap (S_q + x) = \{y_i : \eps_i = +1\}$; a strongly shattered set is therefore shattered by $S_q$ as well
as by $S_q \cup \{0\}$. (This matches the convention of~\cite{MSW}.)

\begin{theorem}\label{thm:finite}
Let $Y \subseteq \F_q$ be a subset of size $k \ge 1$ with $k 2^k \le q$. If $0 \le d \le k$ is an integer
satisfying
\begin{equation}\label{eq:star}
\sum_{i=d}^k \binom{k}{i} > \frac{4(k-1)^2 4^k}{q},
\end{equation}
then some $d$-element subset of $Y$ is strongly shattered.
\end{theorem}

\begin{proof}
Write $Y = \{y_1,\dots,y_k\}$. For $\eps \in \{\pm 1\}^k$, define
\[
N(\eps) = \#\bigl\{x \in \F_q \setminus Y : \chi(y_i - x) = \eps_i \text{ for all } i\bigr\},
\qquad
\tilde N(\eps) = \sum_{x \in \F_q} \prod_{i=1}^k \frac{1 + \eps_i \chi(y_i - x)}{2}.
\]
For $x \notin Y$ the product is the indicator of the event counted by $N(\eps)$; for $x = y_j$, the $j$-th
factor is $1/2$ while every other factor is $0$ or $1$. Hence
\begin{equation}\label{eq:tilde}
N(\eps) \le \tilde N(\eps) \le N(\eps) + \frac{k}{2}.
\end{equation}
Expanding the product gives $\tilde N(\eps) = 2^{-k} \sum_{T \subseteq [k]} \eps_T S_T$, where
\[
S_T = \sum_{x \in \F_q} \chi\bigl(f_T(x)\bigr),
\qquad
f_T(x) = \prod_{i \in T} (y_i - x),
\qquad
S_\emptyset = q.
\]
For every nonempty $T \subseteq [k]$, the polynomial $f_T$ is squarefree of degree $|T|$ with $|T|$ distinct
roots in $\F_q$, and in particular is not a scalar multiple of a square. The Weil
bound~\cite[Theorem~5.41]{LN} therefore yields $|S_T| \le (|T| - 1)\sqrt{q} \le (k - 1)\sqrt{q}$.

Applying Proposition~\ref{prop:abstract}(1) to $\nu = \tilde N$ with $m = q$ and $B = (k - 1)\sqrt{q}$,
hypothesis~\eqref{eq:star} shows that the family $F = \{\eps \in \{\pm 1\}^k : \tilde N(\eps) > q/2^{k+1}\}$
shatters some $I \subseteq [k]$ of size $d$. For every $\eps \in F$, it follows from~\eqref{eq:tilde} and
$k 2^k \le q$ that $N(\eps) \ge \tilde N(\eps) - k/2 > q/2^{k+1} - k/2 \ge 0$, so $N(\eps) \ge 1$. Thus the
subset $Y' = \{y_i : i \in I\}$ is strongly shattered: every sign pattern on $Y'$ extends to some
$\eps \in F$, and any $x$ counted by $N(\eps)$ lies outside $Y \supseteq Y'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $L = \log_2 q \ge 40$, set $k = \lfloor (L - 3\log_2 L - 5)/c_0\rfloor$ and $d = \lceil 3k/4\rceil$,
and let $Y \subseteq \F_q$ be any $k$-element subset.

The function $L - 3\log_2 L - 5$ increases for $L \ge 5$ and exceeds $19.03$ at $L = 40$, so $k \ge 16$.
Moreover $k \le L/c_0 < L$ and $2^k \le q^{1/c_0} \le q^{0.8413}$, while $L \le 2^{0.1587 L}$ for
$L \ge 40$; hence $k 2^k \le q$.

To verify~\eqref{eq:star}, recall from the proof of Lemma~\ref{lem:shatter}(2) that its left-hand side is at
least $2^{H(3/4)k - 2.81}/(k+1)$, whereas its right-hand side is strictly less than $2^{2 + 2k - L} k^2$.
Condition~\eqref{eq:star} therefore holds whenever
\[
L > c_0 k + 4.81 + \log_2\bigl((k+1)k^2\bigr).
\]
Since $k \le L/c_0$ and $L \ge 40 > c_0/(c_0 - 1)$, we have $k + 1 \le L$, so $(k+1)k^2 \le L^3$ and
\[
c_0 k + 4.81 + \log_2\bigl((k+1)k^2\bigr) \le (L - 3\log_2 L - 5) + 4.81 + 3\log_2 L = L - 0.19 < L.
\]
Theorem~\ref{thm:finite} now guarantees a strongly shattered subset of $Y$ of size $d$, and
\[
\VC(S_q) \ge d \ge \frac{3}{4}k \ge \frac{3}{4}\Bigl(\frac{L - 3\log_2 L - 5}{c_0} - 1\Bigr)
= \log_3 q - 3\log_3\log_2 q - \frac{5}{\log_2 3} - \frac{3}{4}.
\]
Since $5/\log_2 3 + 3/4 < 3.91 < 4$, the theorem follows.
\end{proof}

\begin{remark}[Small $q$ and crossover thresholds]
The inequality of Theorem~\ref{thm:main} in fact holds for \emph{every} odd prime power $q$. For
$\log_2 q < 19.1$ its right-hand side is negative. For $18.92 \le \log_2 q < 40$, the integer $k$ above
takes the values $1,\dots,16$; since $k 2^k \le q$ and~\eqref{eq:star} are monotone in $q$, evaluating the
exact binomial tails at the left endpoint of each of these sixteen intervals verifies $q \ge 2^{17} k 2^k$
and shows that the left-hand side of~\eqref{eq:star} exceeds the right-hand side by a factor of at least
$2^8$, while the final chain of inequalities in the proof requires no lower bound on $q$.

Table~\ref{tab:compare} compares Theorem~\ref{thm:finite} and Theorem~\ref{thm:main} with the pointwise
Weil bound $k_0(q)$, defined as the largest $k$ such that
$q > \bigl((k-2)2^{k-1} + 1\bigr)\sqrt{q} + k 2^{k-1}$ (the range in which the pointwise character-sum
argument proves universal shattering). Across $\log_2 q \le 400$, Theorem~\ref{thm:finite} with optimal
$(k, d)$ surpasses $k_0(q)$ from $q \approx 2^{49}$ onwards; the closed-form bound of
Theorem~\ref{thm:main} surpasses $k_0(q)$ from $q \approx 2^{91}$ and exceeds $\tfrac12\log_2 q$ from
$q \approx 2^{132}$.
\end{remark}

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrr}
\toprule
$\log_2 q$ & $40$ & $60$ & $80$ & $100$ & $150$ & $200$ & $300$ \\
\midrule
$k_0(q)$ (pointwise Weil bound, universal) & $17$ & $26$ & $35$ & $45$ & $69$ & $94$ & $143$ \\
Theorem~\ref{thm:finite} (optimal $k, d$) & $17$ & $28$ & $40$ & $52$ & $82$ & $113$ & $175$ \\
Theorem~\ref{thm:main} (rounded up) & $12$ & $23$ & $35$ & $47$ & $77$ & $108$ & $170$ \\
$\tfrac12\log_2 q$ & $20$ & $30$ & $40$ & $50$ & $75$ & $100$ & $150$ \\
\bottomrule
\end{tabular}
\vspace{0.5em}
\caption{Lower bounds for $\VC(S_q)$ evaluated at $q = 2^L$ (the bounds depend only on the size of $q$).
Here $k_0(q)$ is the largest integer $k$ satisfying $q > ((k-2)2^{k-1}+1)\sqrt{q} + k 2^{k-1}$.}
\label{tab:compare}
\end{table}

\section{Legendre symbols with varying modulus}

We require the classical GRH bound for character sums over primes in its conductor-uniform form.

\begin{lemma}\label{lem:grh}
Let $\xi$ be a primitive Dirichlet character modulo $r > 1$ and assume GRH for $L(s,\xi)$. Then for all
$x \ge 2$,
\[
\Bigl|\sum_{p \le x} \xi(p)\Bigr| \ll \sqrt{x}\,\ln^2(rx),
\]
with an absolute implied constant and no restriction on $r$ relative to $x$.
\end{lemma}

\begin{proof}
Under GRH, $\psi(x,\xi) := \sum_{n \le x}\Lambda(n)\xi(n) \ll \sqrt{x}\,\ln^2(rx)$ uniformly for all
$x \ge 2$ and $r > 1$~\cite[Chapter~20]{Dav}; see also~\cite[Theorem~5.15]{IK} (for $\ln r \ge \sqrt{x}$
the estimate is immediate from the trivial bound $\psi(x) \ll x$). Prime powers contribute $O(\sqrt{x})$, so
the same bound holds for $\theta(x,\xi) := \sum_{p \le x}\xi(p)\ln p$. Partial summation then gives
\[
\sum_{p \le x} \xi(p)
= \frac{\theta(x,\xi)}{\ln x} + \int_2^x \frac{\theta(t,\xi)}{t\ln^2 t}\,dt
\ll \sqrt{x}\,\ln^2(rx),
\]
since $\ln^2(rt) \le \ln^2(rx)$ on $[2,x]$ and $\int_2^x t^{-1/2}\ln^{-2} t\,dt \ll \sqrt{x}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grh}]
Let $l_1 < l_2 < \cdots$ denote the primes, let $8 \le k \le \log_2 N$, and consider the primes $p$ in the
interval $(l_k, N]$. For $\eps \in \{\pm 1\}^k$, put
\[
N(\eps) = \#\Bigl\{l_k < p \le N : \leg{l_i}{p} = \eps_i \text{ for all } i\Bigr\}
= 2^{-k}\sum_{T \subseteq [k]} \eps_T S_T,
\qquad
S_T = \sum_{l_k < p \le N} \leg{d_T}{p},
\]
where $d_T = \prod_{i \in T} l_i$. Thus $m := S_\emptyset = \pi(N) - k \ge N/(2\ln N)$ for all sufficiently
large $N$.

Let $T \subseteq [k]$ be nonempty, so that $d_T > 1$ is squarefree. Let $D_T > 1$ be the discriminant of the
real quadratic field $\Q(\sqrt{d_T})$, namely $D_T = d_T$ if $d_T \equiv 1 \pmod 4$ and $D_T = 4 d_T$
otherwise. The Kronecker symbol $\leg{D_T}{\cdot}$ is a primitive non-principal real Dirichlet character
modulo $D_T$, and $\leg{D_T}{p} = \leg{d_T}{p}$ for every odd prime $p \nmid d_T$. Setting
$Q := 4\,l_1\cdots l_k$, we have $D_T \le Q$ and
\[
\ln Q = \ln 4 + \sum_{i=1}^k \ln l_i \ll k\ln k \ll \ln N\,\ln\ln N.
\]
Since $S_T$ differs from $\sum_{p \le N}\leg{D_T}{p}$ in at most $k$ terms, Lemma~\ref{lem:grh} gives
\[
|S_T| \le B := A\sqrt{N}\,(\ln N\,\ln\ln N)^2 \qquad (T \neq \emptyset)
\]
for an absolute constant $A > 0$. Consequently,
\[
\frac{4^{k+1} B^2}{m^2} \le 16 A^2\,\frac{4^k (\ln N)^6 (\ln\ln N)^4}{N}.
\]
By Proposition~\ref{prop:abstract}(2), the family $\{\eps : N(\eps) > m/2^{k+1}\}$ (and hence the family of
realised patterns) shatters a set of $\lceil 3k/4\rceil$ coordinates as soon as
\[
\log_2 N > c_0 k + \log_2(k+1) + 6\log_2\ln N + 4\log_2\ln\ln N + C_1
\]
for a suitable absolute constant $C_1$. Since $k + 1 \le 2\log_2 N$, the right-hand side is strictly bounded
above by $c_0 k + 8\log_2\log_2 N + C_2$ for an absolute constant $C_2$ and all large $N$. Choosing
$k = \lfloor(\log_2 N - 8\log_2\log_2 N - C_2)/c_0\rfloor$ ensures $8 \le k \le \log_2 N$ for large $N$ and
yields a subset of $\{l_1,\dots,l_k\}$ of size $\lceil 3k/4\rceil \ge \log_3 N - O(\log\log N)$ shattered by
primes $p \in (l_k, N]$.
\end{proof}

\begin{remark}
The conductors $D_T$ arising above reach $Q = N^{\Theta(\log\log N)}$, well beyond the length $N$ of the
prime sum. This large-conductor regime is precisely why Lemma~\ref{lem:grh} is required uniformly in $r$,
and it is also the principal obstruction to an unconditional proof.
\end{remark}

\subsection*{An explicit bound}
Weighting primes by $\ln p$ avoids partial summation and, combined with explicit GRH prime ideal estimates,
yields an effective version of Theorem~\ref{thm:grh}. Write $\theta(x) = \sum_{p \le x}\ln p$ and
$\psi(x) = \sum_{n \le x}\Lambda(n)$; for a number field $K$, write
$\psi_K(x) = \sum_{\mathrm{N}\mathfrak{p}^j \le x} \ln\mathrm{N}\mathfrak{p}$, summed over prime ideal
powers of $K$.

\begin{lemma}\label{lem:explicit}
\begin{enumerate}
\item \cite[Corollary~1.2]{GM} Let $K$ be a number field of degree $n_K$ and absolute discriminant
$\Delta_K$, and assume the Riemann hypothesis for $\zeta_K$. Then for all $x \ge 100$,
\[
|\psi_K(x) - x| \le \sqrt{x}\left[\Bigl(\frac{\ln x}{2\pi} + 2\Bigr)\ln\Delta_K
+ \Bigl(\frac{\ln^2 x}{8\pi} + 2\Bigr) n_K\right].
\]
\item \cite[(3.32) and (3.13)]{RoSc} For all $x > 0$ we have $\theta(x) < 1.01624\,x$, and for every
$k \ge 6$ the $k$-th prime satisfies $l_k < k(\ln k + \ln\ln k)$.
\end{enumerate}
\end{lemma}

\begin{theorem}\label{thm:explicit}
Assume the Riemann hypothesis for the Dedekind zeta functions of all real quadratic fields. Then for every
$N \ge 2^{45}$,
\[
\VC(\Leg_N) \ge \log_3 N - 6\log_3\log_2 N - 1,
\]
and a shattered set of this size lies among the first $\lfloor 0.85\log_2 N\rfloor$ primes.
\end{theorem}

\begin{proof}
Let $L = \log_2 N \ge 45$ and $\lambda = \ln N = L\ln 2$. Set $k = \lfloor (L - 6\log_2 L)/c_0\rfloor$ and
$d = \lceil 3k/4\rceil$. The function $L - 6\log_2 L$ increases for $L \ge 9$ and exceeds $12$ at $L = 45$,
so $k \ge 10$. Moreover $k \le L/c_0 < 0.8413\,L$ and $k + 1 \le L$.

\emph{Step 1: the small primes.} Since $t(\ln t + \ln\ln t)$ is increasing and $\ln\ln L \le (\ln L)/e$,
Lemma~\ref{lem:explicit}(2) gives
\[
l_k < 0.8413\,L(\ln L + \ln\ln L) \le 1.151\,L\ln L,
\qquad
\theta(l_k) < 1.17\,L\ln L.
\]
With $Q = 4\,l_1\cdots l_k$ as before, $\ln Q = \ln 4 + \theta(l_k) \le 1.18\,L\ln L \le 0.82\,L\log_2 L$.

\emph{Step 2: the weighted counts.} For $\eps \in \{\pm 1\}^k$, define
\[
\nu(\eps) = \sum_{\substack{l_k < p \le N \\ \leg{l_i}{p} = \eps_i\ \forall i}} \ln p
= 2^{-k}\sum_{T \subseteq [k]} \eps_T S_T,
\qquad
S_T = \sum_{l_k < p \le N} \leg{d_T}{p}\ln p,
\]
so that $m := S_\emptyset = \theta(N) - \theta(l_k)$.

\emph{Step 3: the character sums.} Let $T \subseteq [k]$ be nonempty, put $\xi = \leg{D_T}{\cdot}$ and
$K = \Q(\sqrt{d_T})$. Since $\zeta_K(s) = \zeta(s) L(s,\xi)$ with $L(s,\xi)$ entire, the hypothesis implies
the Riemann hypothesis for $\zeta$ as well, and $\psi_K(x) = \psi(x) + \psi(x,\xi)$. Applying
Lemma~\ref{lem:explicit}(1) to $K$ ($n_K = 2$, $\Delta_K = D_T \le Q$) and to $\Q$ ($n_\Q = 1$,
$\Delta_\Q = 1$) gives
\[
|\psi(N,\xi)| \le |\psi_K(N) - N| + |\psi(N) - N|
\le \sqrt{N}\left[\Bigl(\frac{\lambda}{2\pi} + 2\Bigr)\ln Q + \frac{3\lambda^2}{8\pi} + 6\right].
\]
By Lemma~\ref{lem:explicit}(2), the prime powers $p^j$ with $j \ge 2$ contribute at most
\[
\psi(N) - \theta(N) = \sum_{j=2}^{\lfloor L\rfloor} \theta(N^{1/j})
< 1.01624\bigl(N^{1/2} + N^{1/3} + L N^{1/4}\bigr) \le 2\sqrt{N}.
\]
Because $\xi(p) = \leg{d_T}{p}$ for $p > l_k$ and the primes $p \le l_k$ contribute at most $\theta(l_k)$,
we obtain
\[
|S_T| \le B := \sqrt{N}\left[\Bigl(\frac{\lambda}{2\pi} + 2\Bigr)\ln Q + \frac{3\lambda^2}{8\pi} + 8\right]
+ \theta(l_k).
\]
Using $\lambda/(2\pi) < 0.1104\,L$, $3\lambda^2/(8\pi) < 0.0574\,L^2$, $\theta(l_k) \le \sqrt{N}$ and Step~1,
\[
\frac{B}{\sqrt{N}}
\le L^2 \log_2 L\left(0.0906 + \frac{1.64}{L} + \frac{0.0574}{\log_2 L} + \frac{9}{L^2\log_2 L}\right)
\le \frac{L^2\log_2 L}{7},
\]
since the bracketed factor decreases with $L$ and is less than $0.139$ at $L = 45$.

\emph{Step 4: the main term.} Applying Lemma~\ref{lem:explicit}(1) to $\Q$ together with the bound on
$\psi(N) - \theta(N)$ yields
\[
m \ge N - \sqrt{N}\Bigl(\frac{\lambda^2}{8\pi} + 4\Bigr) - \theta(l_k) \ge 0.999\,N.
\]

\emph{Step 5: conclusion.} By Steps~3 and~4 and the inequality $(\log_2 L)^2 \le L$ (valid for $L \ge 45$),
\[
\frac{4^{k+1} B^2}{m^2}
\le \frac{4^{k+1} L^4 (\log_2 L)^2}{49 \cdot 0.998\,N}
< \frac{4^k L^5}{12\,N}.
\]
On the other hand, since $k + 1 \le L$ and $\log_2 12 > 2.81$,
\[
c_0 k \le L - 6\log_2 L < L - 5\log_2 L - \log_2(k+1) + \log_2 12 - 2.81,
\]
which rearranges to $4^k L^5 / (12 N) < 2^{H(3/4)k - 2.81}/(k+1)$. Proposition~\ref{prop:abstract}(2)
therefore shows that the family $\{\eps : \nu(\eps) > m/2^{k+1}\}$---every member of which is realised by some
prime $p \in (l_k, N]$---shatters a coordinate set of size $d$. Hence $\{l_1,\dots,l_k\}$ contains a subset
shattered by $\Leg_N$ of cardinality
\[
d \ge \frac{3}{4}k \ge \frac{3}{4}\Bigl(\frac{L - 6\log_2 L}{c_0} - 1\Bigr)
= \log_3 N - 6\log_3\log_2 N - \frac{3}{4}.\qedhere
\]
\end{proof}

\begin{remark}
The bound of Theorem~\ref{thm:explicit} surpasses $\tfrac12\log_2 N$ from about $N = 2^{236}$ onwards.
\end{remark}

\section{Limits of the method and open problems}

\subsection{Beyond \texorpdfstring{$\log_3 2$}{log\_3 2}}
By Remark~\ref{rem:opt}, $\log_3 2$ is the exact limit of any argument that feeds an omitted-pattern bound
of the form $M \le k^{O(1)} 4^k / q$ into the Sauer--Shelah lemma. Passing $\log_3 2$ therefore requires
either a sharper bound on the number of omitted patterns or structural information about \emph{which}
patterns are omitted.

The former offers a concrete benchmark. In a random sample of $q$ patterns from $\{\pm 1\}^k$, the expected
number of omitted patterns is roughly $2^k\exp(-q/2^k)$, vastly smaller than $4^k/q$ throughout
$k \le 0.95\log_2 q$. Repeating the optimisation of Remark~\ref{rem:opt} with $4^k$ replaced by
$2^{(2-\delta)k}$ shows that a bound $M \le k^{O(1)} 2^{(2-\delta)k}/q$ for some fixed $\delta \in (0, 0.1]$
(valid for at least one $k$-set $Y \subseteq \F_q$ at each $k \le 0.95\log_2 q$) would immediately improve
the constant from $\log_3 2$ to $1/\log_2(2^{2-\delta} - 1) > \log_3 2$.

Such a saving cannot be extracted from individual bounds on the character sums $S_T$: these sums genuinely
reach order $\sqrt{q}$---indeed, the Weil bound is attained by $Y = \{0, 1, -1\} \subseteq \F_{p^2}$ for
$p \equiv 3 \pmod 4$, where $S_Y = 2p = 2\sqrt{q}$ because the elliptic curve $y^2 = x^3 - x$ is
supersingular---and Lemma~\ref{lem:count} then yields nothing beyond $4^k/q$. Progress must therefore exploit
cancellation \emph{across} subsets $T$, for instance through higher moments of $N(\eps) - q/2^k$, or a
carefully chosen ground set $Y$.

\begin{question}
Does $\VC(S_q) \ge (c - o(1))\log_2 q$ hold for some constant $c > \log_3 2$? In particular, is there a
$\delta > 0$ such that for all large $q$ and all $k \le 0.95\log_2 q$, some $k$-element subset
$Y \subseteq \F_q$ omits at most $2^{(2-\delta)k}/q$ sign patterns?
\end{question}

\subsection{The Legendre family}
Random models predict that $\VC(\Leg_N)$ attains the trivial upper bound asymptotically.

\begin{conjecture}\label{conj:leg}
$\VC(\Leg_N) = (1 + o(1))\log_2 N$.
\end{conjecture}

For $N \le 10^8$, Table~\ref{tab:legendre} records the largest integer $k^*(N)$ such that all $2^k$ sign
patterns on the first $k$ primes are realised by primes $97 < p \le N$ (the lower cutoff $p > 97$ ensures
that $p$ exceeds the first $25$ primes, so all symbols take values in $\{\pm 1\}$). The computation is
exhaustive over all primes up to $10^8$, using quadratic reciprocity.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrr}
\toprule
$N$ & $10^3$ & $10^4$ & $10^5$ & $10^6$ & $10^7$ & $10^8$ \\
\midrule
$k^*(N)$ & $5$ & $7$ & $10$ & $12$ & $15$ & $18$ \\
$\tfrac12\log_2 N$ & $4.98$ & $6.64$ & $8.30$ & $9.97$ & $11.63$ & $13.29$ \\
$\log_2 N$ & $9.97$ & $13.29$ & $16.61$ & $19.93$ & $23.25$ & $26.58$ \\
\bottomrule
\end{tabular}
\vspace{0.5em}
\caption{Exhaustive values of $k^*(N) \le \VC(\Leg_N)$, the largest $k$ such that all $2^k$ sign patterns
on the first $k$ primes are realised by primes $97 < p \le N$.}
\label{tab:legendre}
\end{table}

The ratio $k^*(N)/\log_2 N$ rises from $0.50$ at $N = 10^3$ to $0.68$ at $N = 10^8$, matching the
coupon-collector heuristic $k^*(N) \approx \log_2 \pi(N) - \log_2\ln N$. Notably, $k^*(N)$ already tests a
single prescribed set; proving $k^*(N) > (\tfrac12 + \delta)\log_2 N$ remains open even under GRH.

\begin{question}\label{q:uncond}
Is there an unconditional lower bound $\VC(\Leg_N) \ge c\log N$ for some absolute constant $c > 0$?
\end{question}

Aside from the conditional route noted in Remark~\ref{rem:status}, the best unconditional bound comes from
a result of Lamzouri~\cite[Lemma~6.2]{Lam}: for a small absolute constant $c > 0$, every sign pattern on the
primes up to $c\log N$ is realised by primes $p \le N$ (even within a fixed residue class modulo $4$),
giving $\VC(\Leg_N) \gg \log N / \log\log N$. Overcoming the conductor barrier $Q = N^{\Theta(\log\log N)}$
unconditionally appears to require substantially new analytic input.

\subsection{Further families}
\begin{question}
Does the method of Theorem~\ref{thm:finite} improve the known lower bounds on the VC-dimension of
\begin{enumerate}
\item[(a)] the translates of the subgroup of $r$-th powers in $\F_q$ for fixed $r \ge 3$~\cite{MSW,RS}, and
\item[(b)] the families of Legendre-symbol sequences $n \mapsto \leg{f(n)}{p}$ indexed by polynomials $f$
of bounded degree~\cite{Gy,MS}?
\end{enumerate}
\end{question}

In case~(a), McDonald, Sahay and Wyman~\cite{MSW} proved that every set of size at most
$(1/2 - \delta)\log_r q$ is shattered by translates of the $r$-th powers, and conjectured that the
VC-dimension is again $(1 + o(1))\log_2 q$. In both settings the Weil bound supplies an $L^2$ bound on
deviations from the expected counts. For $r$-th powers with $r \ge 3$, however, the indicator is biased with
density $1/r$, so passing from few omitted patterns to a large shattered set calls for an asymmetric
analogue of Lemma~\ref{lem:shatter} weighted by the $1/r$-product measure; determining the resulting
constant is an inviting problem.

\end{document}